\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[letterpaper,left=1.04in,right=1.04in,top=0.91in,bottom=0.86in,headheight=14pt,headsep=12pt]{geometry}
\usepackage{graphicx,xcolor}
\definecolor{ink}{HTML}{263B42}
\definecolor{rulegrey}{HTML}{BDC9CA}
\makeatletter
\def\ps@study{\def\@oddhead{\small\sffamily\color{ink} Maxwell fields\hfil Phase rigidity and stress noise}%
\let\@evenhead\@oddhead\def\@oddfoot{\hfil\small\sffamily\thepage}\let\@evenfoot\@oddfoot}
\long\def\@makecaption#1#2{\vskip6pt{\footnotesize\noindent
  \textsf{\bfseries\color{ink}#1.}\enspace #2\par}\vskip2pt}
\makeatother
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Finite-energy phase rigidity and stress-noise reconstruction for Maxwell fields},pdfauthor={Mark Gladden - Astra},pdfsubject={Mathematical physics; analysis of PDEs; quantum physics},pdfkeywords={Maxwell equations; electromagnetic duality; finite energy; stress noise; Hadamard states; one-sided spectrum}}
\pdfinfoomitdate=1 \pdftrailerid{} \pdfsuppressptexinfo=15
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\DeclareMathOperator{\curl}{curl}
\DeclareMathOperator{\divg}{div}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\vct}{vec}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\M}{\mathbb M}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\mathrm d}
\newcommand{\vac}{W_{\mathrm{vac}}}
\newcommand{\one}{\mathbf 1}

\title{Finite-energy phase rigidity and stress-noise reconstruction for Maxwell fields}
\author{Mark Gladden - Astra\\[3pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\thispagestyle{plain}
{\parindent=0pt\raggedright
{\color{ink}\fontsize{21}{25}\selectfont\bfseries
Finite-energy phase rigidity and stress-noise\\
reconstruction for Maxwell fields\par}
\vspace{7pt}
{\large Mark Gladden - Astra\par}
\vspace{2pt}{\small EQP.ai research laboratory\par}
\vspace{7pt}{\color{rulegrey}\hrule height .7pt}\par}
\vspace{4pt}
\begin{abstract}
Two smooth source-free Maxwell fields of finite total energy on Minkowski spacetime cannot differ by a continuously varying duality phase while having identical stress. We prove that their relative phase is constant on each connected component of the nonzero set. The decisive step extends a transverse holomorphic amplitude by zero at the boundary of a planar null patch. For centered Hadamard quasifree Maxwell states, the full spacelike stress noise determines the normal two-point function globally, even through rank drops. Within the vacuum-Fock-normal, finite-expected-energy subclass, suppose both anomalous kernels have finite-energy columns of one common temporal-frequency sign in each argument. Equality of mean stress and full symmetrized stress noise then fixes the anomalous kernel up to one constant phase, so the states agree on the global duality-fixed algebra. We do not identify classical phases on disconnected components or recover general mixed-frequency anomalous kernels.
\end{abstract}

\section{What is lost with the phase?}
Let $u=t-z$ and $e=(1,\ii,0)^{T}$. For any smooth scalar profile $a$ and any smooth real function $q$ of $u$, both $e\,a(u)$ and $e\,a(u)e^{\ii q(u)}$ solve the source-free Maxwell equations. They have the same energy density, energy current and every component of stress. Nothing in the pointwise stress distinguishes their phases. Yet every such nonzero plane front has infinite transverse energy. Cutting it off transversely does not preserve the divergence constraint. Is a smoothly changing relative phase compatible with a regular field of finite energy at all?

Use $\M=\R_t\times\R^3$ and units $c=\epsilon_0=1$. The Riemann--Silberstein vector $h=E+\ii B$ obeys
\begin{equation}
  \ii\partial_t h=\curl h,\qquad \divg h=0 .
  \label{eq:max}
\end{equation}
The bilinear dot product is extended from $\R^3$ without conjugation. We write $|h|^2=h^\dagger h$, $U=|h|^2/2$, and $S=E\times B$. In the momentum-flux convention $T_{ij}=U\delta_{ij}-E_iE_j-B_iB_j$, the Hermitian matrix $hh^\dagger$ has entries $U\delta_{ij}-T_{ij}-\ii\epsilon_{ijk}S_k$. Stress equality is precisely equality of these matrices. A field is called null at a nonzero point if $h\cdot h=0$.

\begin{theorem}[Finite-energy rigidity]\label{th:classical}
Let $h,g$ be smooth solutions of \eqref{eq:max} on $\M$ with $hh^\dagger=gg^\dagger$ everywhere. Suppose that on some constant-time slice $t=t_*$ both fields belong to $L^2(\R^3,\dd^3x)$. Then on $O=\{h\ne0\}$ one has $g=c h$ for a smooth unit scalar $c$ with $\dd c=0$. The constant is allowed to depend on the component of $O$.
\end{theorem}

The point is the conclusion on null open sets, including ones with irregular boundaries. In Sections~\ref{sec:rays} and~\ref{sec:plane} the phase gradient first forces straight rays and transports a nonzero quantity along them. Global smoothness rules out focusing. Nonfocusing alone does not settle the question: Section~\ref{sec:plane} gives an exact turning family of planes that avoids focusing along every ray. We show that an entire transverse amplitude would vanish along a line for such a family. In the remaining parallel case it costs infinite transverse energy on an interval of slices.

The corresponding quantum question involves two spacetime arguments. Write $f=E+\ii B$ for the free field, and for a centered quasifree state $\omega$ put
\[
 W_{ij}(x,y)=\omega(f_i(x) f_j(y)^\dagger),\qquad
 A_{ij}(x,y)=\omega(f_i(x) f_j(y)).
\]
Vacuum duality invariance gives $A_{\rm vac}=0$. The Hadamard property makes $W-\vac$ and $A$ smooth. The self-dual fields commute with each other (their commutator has charge two, whereas the free-field commutator is a duality-invariant scalar). Thus $A(x,y)=A(y,x)^T$. All kernels satisfy the field equations in the appropriate arguments.

We compare all expectations of the vacuum-normal-ordered smeared stress $T(\varphi)$ and the real symmetric bilinear noise
\[
 N_\omega(\varphi,\psi)=\tfrac12\omega\!\left(\{\delta T(\varphi),\delta T(\psi)\}\right),
 \qquad \delta T(\varphi)=T(\varphi)-\omega(T(\varphi))\one ,
\]
for smooth compactly supported tensor tests. This means the full bidistribution, not the variance of one detector. On separated spacelike pairs, vacuum subtraction at each point only changes a one-point term and hence does not affect the connected covariance.

\begin{theorem}[Recovery from stress noise]\label{th:quant}
For centered Hadamard quasifree Maxwell states on $\M$, equality of the connected symmetrized stress noise on spacelike pairs implies $W_1=W_2$ as distributions. No finite-energy or Fock-normality assumption is needed for this conclusion.

For the second conclusion, keep the centered quasifree Hadamard hypotheses and suppose both states are normal in vacuum Fock space and have finite expected total free energy. Assume, in addition, that for \emph{both} anomalous kernels, every first-argument column at a fixed second argument is a smooth finite-energy Maxwell field, with initial data in $\mathbf{1}_{[0,\infty)}(\epsilon\,\curl)L^2$ for one sign $\epsilon\in\{+1,-1\}$. This single sign must work for every column in both states, also after transposition and exchange of arguments. If mean stress and full connected symmetrized stress noise agree, then
\[
 W_1=W_2,\qquad A_2=e^{\ii\chi} A_1
\]
for one constant $\chi$. In particular the states agree on the global duality-fixed algebra.
\end{theorem}

The normal result uses invertibility only in small spacelike collars of the light cone. Its proof in Section~\ref{sec:normal} explains how the weakest vacuum polarization channel, not just the leading singular one, anchors the phase. The anomalous result combines the classical theorem with one-sided spectral continuation in each argument (Section~\ref{sec:anomalous}). The fixed-column assumptions do not follow here from finite expected energy. A state in the spectral class is compared only with another state in that class. The fixed algebra is taken in the vacuum Fock representation, as specified in Section~\ref{sec:anomalous}.

For non-null fields, classical Rainich theory already recovers the field from its stress up to constant duality rotation; see Ferrando and S\'aez~\cite[Thm.~2]{FS}. For null fields in flat spacetime, Bia{\l}ynicki-Birula~\cite[Eqs.~(4)--(11)]{BB} derived the scalar-multiplier equations and the transverse holomorphic freedom of a plane wave. A unit multiplier specializes those equations to our local phase equations. Torre~\cite{Torre} describes the arbitrary one-function freedom in the twist-free local null electrovacuum reconstruction. Newman~\cite{Newman} studies a diverging principal null congruence in Minkowski space. The comparison here is on a fixed flat background, with neither an Einstein equation nor a global congruence hypothesis. For prescribed plane fronts, Hogan and Puetzfeld~\cite[App.~A]{Hogan} already exhibit a transverse analytic amplitude divided by a real affine factor and allow the propagation direction to turn. Our argument must deduce this local form from equal stress and then control the boundary of a maximal patch of an otherwise arbitrary smooth field.

Phillips and Hu~\cite{Hu} compute the forward noise kernel for a scalar field. Wu and Ford~\cite[Sec.~II]{WF} isolate the singular, state-dependent Wick cross term in electromagnetic stress fluctuations. In a higher-spin conformal field theory, Alba and Diab~\cite[Sec.~4]{AD} extract a bilocal field-strength contraction from a projected light-cone product of stress tensors in the free-vector case. These results do not identify a state's full normal two-point function from its spacelike stress noise. That inverse implication for centered Hadamard quasifree Maxwell states is the first assertion of Theorem~\ref{th:quant}.

\section{A varying phase picks out complete rays}\label{sec:rays}
At a nonzero point equality of the positive rank-one matrices determines $g=c h$ with $c=h^\dagger g/|h|^2$ and $|c|=1$. Work on the open subset $V=\{h\ne0,\ \dd c\ne0\}$ and locally write $c=e^{\ii q}$. All derivatives of the phase are independent of the choice of local argument. Subtracting the two Maxwell systems gives
\begin{equation}
  \nabla q\cdot h=0,\qquad \nabla q\times h=\ii s h,\qquad s=\partial_t q .
  \label{eq:phase}
\end{equation}
If $s=0$, a nonzero real gradient would have to be both parallel and orthogonal to $h$. Thus $s\ne0$ on $V$. Squaring the cross-product equation yields $|\nabla q|^2=s^2$, and taking its bilinear dot product with $h$ gives $h\cdot h=0$. Consequently $E,B$ are perpendicular with equal length, and $n=S/U$ is a unit vector with $n\times h=-\ii h$. Equation~\eqref{eq:phase} gives
\begin{equation}
  \nabla q=-s n,\qquad Lq=0,\qquad L=\partial_t+n\cdot\nabla.
  \label{eq:L}
\end{equation}
Conservation of energy and momentum for \eqref{eq:max}, using $T_{ij}=Un_i n_j$ on $V$, yields $L U=-(\divg n) U$ and $Ln=0$. Differentiating $Lq=0$ in any spacetime coordinate gives
\begin{equation}
 L(\partial_\alpha q)=-(\partial_\alpha n)\cdot\nabla q=0 .
 \label{eq:transport}
\end{equation}
In particular $s$ is transported, as is $n$.

Let $P=I-nn^T$, $J_{ij}=\partial_j n_i$ and $B_{\rm opt}=PJP$. The antisymmetric part of the screen derivative $B_{\rm opt}$ vanishes: for two spatial vectors perpendicular to $n$, the Hessian of $q$ restricts by \eqref{eq:L} to $-s$ times that derivative. To see that its traceless symmetric part vanishes as well, rotate a constant frame at the chosen point so that $n=(0,0,1)$ and choose a constant phase for which $h=a(1,\ii,0)$, $a>0$. Differentiating $h\cdot h=n\cdot h=0$ on $V$ gives
\[
 \partial_j h_y=\ii\partial_j h_x,\qquad
 \partial_j h_z=-a(\partial_j n_x+\ii\partial_j n_y).
\]
Substitution in $h\cdot\curl h=\ii h\cdot \partial_t h=0$ gives $\partial_x n_x=\partial_y n_y$ and $\partial_x n_y=-\partial_y n_x$. These are the shear equations. Hence
\begin{equation}
  B_{\rm opt}=\rho P,\qquad \divg n=2\rho .
\end{equation}
No differentiability of $n$ at a zero of $h$ is being used.

\begin{lemma}\label{le:rays}
The ray through each point of $V$ lies in $V$ for all real times, and $\rho=0$ there.
\end{lemma}
\begin{proof}
On its maximal interval in $V$ the ray is $x=x_0+(t-t_0)n_0$, since $Ln=0$. Differentiating that equation gives $LJ=-J^2$. Since $PJ=J$ and $LP=0$, projection gives $L B_{\rm opt}=-PJ^2P=-(PJP)^2$. Write $\ell=t-t_0$. Integration of the scalar equations on this interval gives
\begin{equation}
 \rho=\frac{\rho_0}{1+\rho_0\ell},\quad
 U=\frac{U_0}{(1+\rho_0\ell)^2},\quad s=s_0\ne0 .
 \label{eq:opt}
\end{equation}
A finite endpoint off the pole gives a finite spatial point with strictly positive limiting energy density. There $c$ is smooth and $\partial_t c=\ii c s_0$ in the limit is nonzero. Thus the endpoint is in $V$ and cannot be an endpoint. If $\rho_0\ne0$, the ray must reach the pole in one time direction without an earlier exit, making $U$ unbounded at a finite spacetime point of the global smooth field. Therefore $\rho_0=0$, and the same endpoint argument now extends the ray both ways.
\end{proof}

\section{The transverse obstruction}\label{sec:plane}
Zero optical expansion concerns a single ray congruence on a leaf. It does not force the neighboring leaves to be parallel. To see the distinction explicitly, solve locally for $q$ in
\[
  t-x\sin q-z\cos q=q,\qquad D=1+x\cos q-z\sin q .
\]
On $D\ne0$ an exact example is
\[
  h=\frac{(\cos q,\ii,-\sin q)^T}{D},\qquad
  g=e^{\ii q}h,\qquad N=(\sin q,0,\cos q)^T.
\]
Here $N$ is the propagation direction. Indeed, $q_t=D^{-1}$ and $\nabla q=-N/D$, so the divergence of $h$ vanishes after the derivative of $D$ along the circular polarization cancels the derivative of the numerator. Applying the same derivatives to the curl gives $\curl h=\ii h_t$, and \eqref{eq:phase} gives the equations for $g$. The screen derivative of $N$ vanishes, although $N'(q)$ is a unit vector. The pole is transverse to the rays: on $q=0$ it is the line $x=-1$ in the plane $z=t$. The example is neither globally smooth nor finite in energy. Figure~\ref{fig:turning} shows why completeness of one ray does not remove the transverse pole.

\begin{figure}[tbp]
\centering\includegraphics[width=.97\linewidth]{figures/turning-leaves.pdf}
\caption{\textbf{Zero expansion does not make neighboring leaves parallel.}
(a) Intersections of three exact phase planes with $t=y=0$, shown on regular segments where $D>0$. (b) On the central leaf $q=0$ one has $z=t$. At fixed $y$, rays have constant $x$ (arrows), so no regular ray reaches the pole $x=-1$ (dashed). Returning the suppressed $y$ coordinate gives a whole line of poles at each time. This is a local, singular example.}\label{fig:turning}
\end{figure}

\subsection{The amplitude on a maximal patch}
We return to a putative point of $V$. Since $B_{\rm opt}=0$ and $n^TJ=0$, the spatial derivative of $n$ vanishes in every direction perpendicular to $n$. Tangent vectors to a spacetime level of $q$ are spanned by these two screen directions together with $L$, which also kills $n$. Locally $q$ is a submersion, so $n=N(q)$. The function $t-n\cdot x$ likewise has zero derivative along the leaf. Hence for a smooth real $b$ we have
\begin{equation}
 t-N(q)\cdot x=b(q),\qquad D(q,x)=b'(q)+N'(q)\cdot x,\qquad s=1/D.
 \label{eq:leaf}
\end{equation}
Choose a smooth circular polarization $e(q)$ with $N\cdot e=e\cdot e=0$, $e^\dagger e=2$ and $N\times e=-\ii e$. Write $h=e(q)\lambda$. At fixed time the transverse derivative in the direction $e$ fixes $q$. Using $N\cdot e'=-N'\cdot e$, the divergence equation becomes
\[
 e\cdot\nabla\lambda+\lambda(N'\cdot e)/D=0,
 \qquad e\cdot\nabla(D\lambda)=0 .
\]
On a fixed plane the last operator is a constant multiple of $\partial_{\bar z}$ in an oriented Euclidean coordinate $z$. Thus $\mu=D\lambda$ is holomorphic there.

Fix a point $(t_0,x_0)$ on such a leaf, write $q_0$ for its phase and let $\Pi$ be its full spatial plane at $t_0$. Take the connected level patch $G\subset\Pi$ obtained by continuation within $V$ from $x_0$ at fixed time and fixed phase. More explicitly one may take the component of the level of $c(t_0,\cdot)$ in $V_{t_0}$ through $x_0$. It is a smooth regular level surface by $|\nabla q|=|s|\ne0$. Its normal is constant, so it is open in $\Pi$. On overlapping submersion charts take arguments of $c$ differing at most by an additive multiple of $2\pi$. The functions $N,b$ agree as germs in that argument on the overlap. Consequently $N'(q_0)$ and $b'(q_0)$ agree along any chain of such charts in $G$. One fixed affine function $D(x)=b'(q_0)+N'(q_0)\cdot x$ therefore gives \eqref{eq:leaf} throughout $G$. We use a single polarization $e_0$ on this plane, so that $\mu=D e_0^\dagger h/2$.

\begin{lemma}\label{le:boundary}
At every finite boundary point of $G$ in $\Pi$ one has $h=0$. Extending $\mu$ by zero off $G$ gives an entire holomorphic function on $\Pi$.
\end{lemma}
\begin{proof}
Suppose $h(p)\ne0$ at such a boundary point. Then $c$ and a local phase derivative $s$ are smooth in a neighborhood of $p$. If $D(p)=0$, then $s=1/D$ along $G$ would be unbounded there. Otherwise $s(p)=1/D(p)\ne0$, so $p\in V_{t_0}$, with the same value of $c$ as on $G$. In a submersion chart at $p$ that level is a connected planar disk after shrinking the chart. Its normal is the limit from $G$, and the disk meets $G$. It continues the same component to $p$, contrary to $p\in\partial_\Pi G$. This proves the boundary assertion. The affine factor $D$ is bounded on compact subsets of the plane. Therefore the extension by zero is continuous even for an irregular boundary. It is holomorphic on its nonzero locus, so Rad\'o's theorem~\cite[Thm.~7.4.8]{Lebl} makes it holomorphic on the whole plane.
\end{proof}

If $N'(q_0)\ne0$, then it is a nonzero vector tangent to $\Pi$, since $N$ is a unit vector. The zero set of $D$ is a complete line in that plane. This line misses $G$, where $sD=1$. Thus the entire extension vanishes along a line and hence identically, whereas $\mu(x_0)\ne0$. It follows that $N'(q_0)=0$. This argument applies at every point of $V$.

\subsection{An interval of planes, not just one}
Around the initial point $N$ is now constant, and $D=b'(q)\ne0$. At $t=t_0$, an open interval $I$ of phase values gives distinct parallel planes $N\cdot x=t_0-b(q)$. Shrink $I$ so that $|b'|$ is bounded away from zero and every plane contains a point of the original chart. On each plane the zero-extended $\lambda=\mu/b'(q)$ is nonzero and entire. Such a function is not in $L^2(\C)$: its squared modulus at any point is at most its squared integral over the radius-$r$ disk divided by $\pi r^2$.

On the chosen patch the physical density $|h|^2$ equals $2|\lambda|^2$. Elsewhere on that plane the extension is zero and the true density is nonnegative. The transverse integral of the true density is thus infinite for each plane in the interval. Tonelli's theorem in the ordinary coordinate $N\cdot x$ contradicts the finite spatial energy at $t_0$. The Maxwell evolution preserves the Euclidean $L^2(\R^3,\dd^3x)$ norm from the assumed time $t_*$ to $t_0$. This proves $V=\varnothing$ and completes that theorem. The proof has not transported a phase through any characteristic zero set.

\section{Recovering the normal two-point function}\label{sec:normal}
At spacelike separated $x,y$ all fields commute between locations. Assemble the Wick products in the Hermitian matrix $M_{ij}={:}f_i f_j^\dagger{:}$. Its real symmetric part is $\delta_{ij}T_{00}-T_{ij}$ and its imaginary antisymmetric part is $-\epsilon_{ijk}S_k$, with $S$ the Wick-ordered energy current. Thus the nine real components are determined by stress. Complex bilinear extension of the real, symmetrized data now gives the ordered connected covariances of entries of $M$ at $x,y$; the entries need not themselves be self-adjoint. Write $W=W(x,y)$ and $A=A(x,y)$. Wick contraction gives
\begin{equation}
 C_{ij,kl}=W_{il}\overline{W_{jk}}+A_{ik}\overline{A_{jl}} .
 \label{eq:wick}
\end{equation}
The $(i,j)$ entry of $\mathcal L(B)=WBW^\dagger+AB^T A^\dagger$ is $\sum_{k,l}C_{ij,kl}B_{lk}$. The transpose on the anomalous term is essential. The pointwise inverse needed here is exact even when $A$ has small rank.

\begin{lemma}\label{le:pair}
Let $d\ge3$ and $W$ be invertible. If two pairs $(W,A)$ and $(V,C)$ of $d$-dimensional complex square matrices induce the same $\mathcal L$, then $V=e^{\ii\phi}W$ and $C=e^{\ii\psi}A$.
\end{lemma}
\begin{proof}
Normalize the outputs by conjugating with $W^{-1}$, obtaining pairs $(I,D)$ and $(S,F)$. At $B=zz^\dagger$ each output is a sum of two positive outer products. Its range contains $Sz$ and lies in $\operatorname{span}(z,D\bar z)$. Hence $z\wedge Sz\wedge D\bar z=0$. Complexifying this polynomial identity gives $z\wedge Sz\wedge Dw=0$ for independent complex $z,w$: a polynomial vanishing on $(z,\bar z)$ vanishes identically by passage to real and imaginary coordinates. If $\rank D\ge3$, no noncollinear $z,Sz$ could span the range of $D$ or contain it. If $\rank D=2$, such a span would equal the range of $D$, impossible for $z$ outside that range. By density $Sz$ is collinear with $z$ for all $z$. Applying this to basis vectors and their pairwise sums gives $S=\alpha I$.

By complex linearity the matrix identity holds on all $B$. Substitute $B^T$ for $B$. It gives $(1-|\alpha|^2)B^T=F B F^\dagger-D B D^\dagger$. For a map $\Phi$, write $J(\Phi)=\sum_{ij}E_{ij}\otimes\Phi(E_{ij})$. The Choi matrix of transposition is the swap operator of rank $d^2$. Each one-factor conjugation on the right has Choi rank at most one. Thus $|\alpha|=1$, and equality of those two one-factor maps gives $F=e^{\ii\psi}D$ by equality of their vectorized outer products.

Suppose instead $\rank D\le1$. Write $D=v r^T$ so $DB^TD^\dagger=K B K^\dagger$, where $K=v r^\dagger$. The full Choi matrix is then positive of rank at most two. If $F$ had rank $j\ge2$, the Choi matrix of $F B^T F^\dagger$ would have $j(j+1)/2$ positive eigenvalues. Indeed, after singular-value changes of bases its nonzero part is a diagonally weighted swap on $j$ coordinates, with positive diagonal modes and one positive and one negative mode per unordered distinct pair. Adding the positive Choi matrix of $S B S^\dagger$ cannot decrease positive inertia. Therefore $\rank F\le1$ and its transposed term is likewise an ordinary conjugation by a rank-at-most-one $K'$. The competing Choi vectors for $S,K'$ lie in the span of the vectors of $I,K$. If $K=0$ this span is a line, forcing $K'=0$ and $S$ unit scalar. If $K\ne0$, every matrix $\alpha I+\beta K$ with $\alpha\ne0$ has rank at least $d-1\ge2$. Hence $K'=\beta K$. Writing $S=\alpha I+\gamma K$ and comparing coefficients in the independent two-vector outer products gives $|\alpha|=1$, $\alpha\bar\gamma=0$ and $|\beta|=1$. The two transposed terms are equal, and substitution of $B^T$ again recovers $F$ up to phase.
\end{proof}

\subsection{A spacelike collar at every cone point}
Fix $y$ and put $\tau=x^0-y^0$, $r=\boldsymbol x-\boldsymbol y$, $R=|r|$, $p=R^2-\tau^2$, $\kappa=2\hbar/\pi^2$. In the above normalization the vacuum matrix at spacelike separation is
\begin{equation}
 \vac=\kappa\,\frac{2rr^T-(R^2+\tau^2)I-2\ii\tau[r]_\times}{p^3},
 \qquad [r]_\times v=r\times v .
 \label{eq:vac}
\end{equation}
For example, the equal-time mode sum for $E$ and $B$ reduces off the diagonal to $2\hbar(\partial_i\partial_j-\delta_{ij}\Delta)(4\pi^2 R^2)^{-1}$. The mixed equal-time terms vanish there. This gives $\vac(0,r)=\kappa(2rr^T/R^2-I)/R^4$. Expression~\eqref{eq:vac} has this value, has divergence-free columns and obeys $\ii\partial_\tau\vac=\curl_r\vac$, as follows by differentiation. Finite propagation gives uniqueness in $R>|\tau|$ from the equal-time data off the spatial origin. This derivation uses no null or coincident product of distributions.

On the longitudinal direction $r/R$ the eigenvalue is $\kappa/p^2$ and on the two circular directions the eigenvalues are $-\kappa(R\pm\tau)^2/p^3$. The matrix is Hermitian here. Its smallest singular value is
\begin{equation}
 m(\tau,R)=\frac{\kappa}{(R+|\tau|)^3(R-|\tau|)} .
 \label{eq:min}
\end{equation}
Figure~\ref{fig:vacuum} compares the three channel magnitudes at a fixed spatial separation. At a nonvertex point on the cone even the smallest singular value diverges from the spacelike side. Moreover $m\ge\kappa/\epsilon^4$ on the entire punctured spacelike region $R+|\tau|<\epsilon$. The two smooth Hadamard corrections $S_a=W_a-\vac$ are bounded on compact neighborhoods. It follows that the normal-covariance matrices are invertible in a sufficiently thin connected spacelike collar of each nonvertex cone point, and in a full punctured spacelike neighborhood of the vertex.

On each collar the bound $\sigma_{\min}(W_1)\ge m-\lVert S_1\rVert_{\rm op}$ also tends to infinity toward the cone. By Lemma~\ref{le:pair}, $W_2=cW_1$ throughout any such collar. The scalar $c=d^{-1}\tr(W_2W_1^{-1})$, here $d=3$, is smooth and unitary. Invertibility and the divergence and evolution equations give, successively,
\[
 (\nabla c)^T W_1=0\ \Longrightarrow\ \nabla c=0,\qquad
 (\partial_t c)W_1=0\ \Longrightarrow\ \partial_t c=0 .
\]
Hence $c$ is constant in each connected collar. Since $W_2-W_1$ is smooth and $m\to\infty$, the constant equals one. At the vertex use connectedness of $R>|\tau|$, $0<R+|\tau|<\epsilon$ in three spatial dimensions and take a limit toward its tip. We have proved that the smooth difference vanishes on the whole cone and on the small spacelike neighborhood at the vertex. No assertion about connectedness of the full-rank locus elsewhere has entered.

\begin{figure}[tbp]
\centering\includegraphics[width=.97\linewidth]{figures/vacuum-channels.pdf}
\caption{\textbf{Even the weakest vacuum channel diverges.}
Markers give the three singular values of $\vac/\kappa$ evaluated from~\eqref{eq:vac} at $R=1$ and five spacelike gaps $\delta=1-\tau$. Both axes are logarithmic; segments guide the eye, not a fit. The weak circular channel grows as $1/(8\delta)$, compared with $1/(4\delta^2)$ longitudinally and $1/(2\delta^3)$ in the strong circular channel. It is the slowest divergence that guarantees invertibility against a bounded correction.}\label{fig:vacuum}
\end{figure}

\subsection{From the cone to all separations}
Translate $y$ to zero and take a column $u$ of $W_2-W_1$. For $t>0$, local energy conservation gives
\[
 \frac{\dd}{\dd t}\int_{|\boldsymbol x|<t}\frac{|u|^2}{2}\,\dd^3x
 =\int_{|\boldsymbol x|=t}
 \left(\frac{|u|^2}{2}-(\Re u\times\Im u)\cdot\widehat x\right)\dd S=0 .
\]
The last equality uses the entire zero trace of the smooth field. The integral tends to zero at the vertex, so $u=0$ in the future cone, and the time-reversed argument gives the past cone. Together with the near-vertex spacelike set these contain $\R\times B_{\epsilon/3}(0)$: for $|t|\ge\epsilon/3$ the ball lies inside the cone, and for smaller times any spacelike point in that ball has $R+|t|<\epsilon$.

Each component of $u$ satisfies the scalar wave equation. For the time-independent Euclidean Laplacian, a smooth wave vanishing on $(-T,T)\times B$ vanishes for $|t|+\operatorname{dist}(x,B)<T$~\cite[Thm.~3.24]{Laurent}. There is no potential or boundary here. Taking $T$ arbitrarily large gives $u=0$ on $\M$, without assuming finite column energy for $W$ or real analyticity of either state. This proves the first assertion of Theorem~\ref{th:quant}.

\section{The remaining phase of the anomalous kernel}\label{sec:anomalous}
At non-null separated pairs, four-dimensional massless Maxwell commutators vanish: their free-field kernels are derivatives of the massless Pauli--Jordan distribution supported on the cone. Equation~\eqref{eq:wick} is therefore valid also at strictly timelike separation. After subtracting the common normal term and reshuffling $(i,k)$ and $(j,l)$, the remaining data give
\begin{equation}
  Q_{A_1}(x,y)=Q_{A_2}(x,y),\qquad
  Q_A=\vct(A)\vct(A)^\dagger .
  \label{eq:Q}
\end{equation}
This identity extends across the cone and diagonal by smoothness of $A$. In particular $A_1=0$ forces $A_2=0$ without an energy or frequency hypothesis. More generally the nonzero kernels differ by a smooth unit multiplier $c(x,y)$ on their common nonzero set. Equality of \eqref{eq:Q} is pointwise in the \emph{pair}. It gives no direct comparison between phases at two independent pairs.

The temporal continuation in the next lemma is the semibounded-Hamiltonian argument of Hegerfeldt~\cite[Eqs.~(7)--(10)]{Hegerfeldt}. The spatial continuation is a separate wave-equation step. The single-sign uniqueness used here also follows from the fractional-Laplacian uniqueness theorem of Ghosh, Salo and Uhlmann~\cite[Thm.~1.2]{GSU} on one spatial slice. This continuation applies after a common phase has been found on an open patch; it does not recover that phase from the noise.

\begin{lemma}[One-sided uniqueness]\label{le:sign}
Let $u$ be a smooth finite-energy Maxwell solution with initial vector in either the nonnegative or the nonpositive spectral subspace of curl. If $u$ vanishes on a nonempty spacetime open set, then $u$ vanishes everywhere.
\end{lemma}
\begin{proof}
The generator $H=\curl$ on the divergence-free complex $L^2$ space is self-adjoint by spatial Fourier transform; its transverse symbol $\ii\xi\times$ is Hermitian. In the nonnegative spectral subspace $u(t)=\exp(-\ii tH)u(0)$ extends weakly to the lower half-plane. Indeed, for a compactly supported spatial vector test $\varphi$ the scalar $F(z)=\langle\varphi,e^{-\ii zH}u(0)\rangle$ is a bounded holomorphic function there, continuous to the real axis by the spectral theorem. The inner product may be taken in the ambient vector $L^2$, so the spatial test need not itself be transverse. If $u=0$ on $I\times B$, each test supported in $B$ gives $F=0$ on $I$. Schwarz reflection across any compact subinterval of $I$, followed by the identity theorem and boundary continuity, gives $F=0$ on the entire real line. Thus $u=0$ on $\R\times B$. Apply the wave continuation used in Section~\ref{sec:normal}. For nonpositive spectrum take the upper half-plane instead.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:quant}]
If $A_1\not\equiv0$, choose a point $(x_0,y_0)$ with a nonzero entry. On a small product neighborhood the same entry remains nonzero and $A_2=c A_1$. For each fixed $y$ the chosen column of $A_2$ and the corresponding column of $A_1$ have equal pointwise stress on all spacetime by \eqref{eq:Q}. Both are smooth finite-energy solutions, so Theorem~\ref{th:classical} gives $\dd_x c=0$ on the product neighborhood. Using the row through the nonzero entry after exchanging variables gives $\dd_y c=0$. On a smaller connected product $U\times V$, $c$ is therefore one constant $c_0$.

Figure~\ref{fig:product} depicts the two continuations. Set $D=A_2-c_0 A_1$. Its columns vanish on $U$ for each $y\in V$. Both original kernels have the same frequency sign, so their difference has that sign as well. Lemma~\ref{le:sign} extends this zero to $\M\times V$. For each fixed $x$, the transposed columns in $y$ now vanish on $V$; another application gives $D=0$ everywhere. The case $A_1=0$ follows directly from \eqref{eq:Q}. Finally a global duality rotation $f\mapsto e^{\ii\chi/2} f$ fixes $W$ and multiplies $A$ by $e^{\ii\chi}$. Centered quasifree states are determined by their two-point functions and the fixed commutators. The states are thus in one duality orbit and have equal restrictions to the fixed algebra.
\end{proof}

\begin{figure}[tbp]
\centering\includegraphics[width=.97\linewidth]{figures/two-variable-continuation.pdf}
\caption{\textbf{Extending one anomalous phase in two arguments.} Hatching marks where $A_2-c_0 A_1$ is known to vanish; each axis schematically denotes all spacetime values of one argument. Componentwise rigidity supplies the first product neighborhood. With finite-energy columns of a common frequency sign, Lemma~\ref{le:sign} first extends the zero in $x$ for each $y\in V$, then in $y$ for every $x$. No such extension is claimed for mixed frequencies.}\label{fig:product}
\end{figure}

\paragraph{What fixed-algebra equality tests.}
For the bounded-observable formulation let $\mathfrak M$ be the von Neumann algebra generated by smeared Weyl operators in vacuum Fock space, and let $\mathfrak M^{U(1)}$ be its fixed points under global duality. The weak operator average of any finite product of Weyl operators over the compact duality group belongs to $\mathfrak M^{U(1)}$. No operator-norm integral in the abstract Weyl algebra is required.

Equality of normal states on those averages gives equality of the corresponding averaged characteristic functions. Differentiate a product with independently varied real smears at zero and polarize: this recovers ordered neutral second and fourth moments. Indeed, at fixed rotation the product expectation is a Gaussian characteristic function times the Weyl commutator phase. Its derivatives through order four are uniformly bounded for bounded parameters and all rotation angles. Averaging therefore commutes with differentiation; terms of nonzero charge integrate to zero. Taking the charge patterns $(+,-)$ and $(+,+,-,-)$ gives $W$ and, after subtraction of the two normal Wick terms,
\[
           A(u,v)\,\overline{A(w,z)}
\]
for four independent smears. Relative to one pair with $A_1(u,v)\ne0$, equality of these products fixes a single unit scalar for all pairs. If $A_1=0$, taking the same pair twice gives $A_2=0$. Conversely a duality rotation clearly preserves the restriction. This is a test of the \emph{fixed algebra}, not a claim that stress noise at two locations supplies these four independent smears.

\paragraph{States with nonzero one-sided kernel.}
Choose finitely many smooth finite-energy one-sign Maxwell modes $h_j$ that are Fock-admissible coherent displacements (for example wave packets with smooth Fourier amplitudes supported away from zero). Mix the coherent states with displacement $\sum z_jh_j$ over a centered, not necessarily circular, complex Gaussian law. For $N_{jk}=\mathbb E[z_j\bar z_k]$ and $M_{jk}=\mathbb E[z_jz_k]$,
\[
 W=\vac+\sum_{jk}N_{jk} h_j(x)h_k(y)^\dagger,\qquad
 A=\sum_{jk}M_{jk}h_j(x)h_k(y)^T .
\]
These are centered quasifree states by their Gaussian characteristic functions. The mixture of coherent density operators is normal, the expected energy is finite, and a finite smooth correction preserves Hadamard form. Positive real quadrature covariance need not force $M=0$: a single mode with unequal positive quadrature variances already suffices. This shows the spectral restriction is nonempty beyond the duality-invariant case. The theorem does not require finite rank or a classical mixture representation.

\section{What a classical obstruction would imply}
Theorems~\ref{th:classical} and~\ref{th:quant} close different parts of the inverse problem. It is useful to see why phases on disconnected classical components, even if locally constant, could still matter in a centered comparison.

\begin{proposition}[Conditional obstruction]
If two globally smooth finite-energy Maxwell fields $h,g$ are vacuum-Fock-admissible as coherent displacements, have equal pointwise stress, and are not related by one constant phase, then centered Fock-normal finite-energy Hadamard quasifree states exist with the same mean stress and full stress noise but distinct restrictions to the duality-fixed algebra.
\end{proposition}
\begin{proof}
In both states use the coherent displacement $z_1h+z_2g$, averaged over centered complex Gaussian coefficients with normal covariance $nI_2$, $n>0$. Choose the two pseudocovariances $\operatorname{diag}(m,0)$ and $\operatorname{diag}(0,m)$ with $0<|m|<n$. Real quadrature eigenvalues for the noncircular coordinate are $(n\pm|m|)/2$, so these are positive probability laws. The normal kernel in both mixtures is $\vac+n(h(x)h(y)^\dagger+g(x)g(y)^\dagger)$; the anomalous kernels are $mh(x)h(y)^T$ and $mg(x)g(y)^T$. As $g=c h$ where $h\ne0$, their pointwise outer products agree, including at zeros. All singular normal terms are common and all anomalous terms are smooth and identical in the Wick noise, so the full bidistributions agree, not just their off-cone restrictions. The common normal kernel gives the same mean stress. Normality, finite energy and Hadamard form follow as in the preceding construction.

The displacements are linearly independent over $\C$, since a proportional pair of equal nonzero stress differs only by constant phase. Some complex linear combination $\ell$ of compactly supported tests therefore satisfies $\ell(h)=1$ and $\ell(g)=0$. For the charge-one smeared field $X=f(\ell)$, the vacuum-normal-ordered neutral observable \({:}X^2(X^\dagger)^2{:}\) has expectations $\mathbb E|z_1|^4=2n^2+|m|^2$ and $2n^2$, respectively. If all bounded duality-averaged Weyl products agreed, their differentiated fourth moments would agree by the preceding argument. Thus a bounded fixed observable also separates the states. This gives the required difference on the fixed algebra.
\end{proof}

No pair satisfying this proposition's hypotheses has been constructed here. Theorem~\ref{th:classical} says such a pair would need unequal constants on different nonzero components, not a continuously varying phase. The one-sided continuation in Lemma~\ref{le:sign} does not cross an arbitrary zero set for a mixed-frequency solution. Nor is evaluating a smooth field kernel at a fixed unsmeared argument a bounded operation on the energy space merely because the total state energy is finite. This argument leaves the unrestricted anomalous inverse unresolved. It gives no finite-detector protocol, finite-time stability estimate, curved-background extension, or conclusion for jointly displaced and squeezed states.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra models and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}